\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\AX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\Ical}{\mathcal I}

\newcommand{\CT}{\operatorname{CT}}

\newcommand{\bb}{\mathbf 1}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Mass variation and invariant distributions on the five-particle cut},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Mass variation on the five-particle cut]{Mass variation and invariant distributions on the five-particle cut}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
For five unit masses in two space-time dimensions we reconstruct the joint law of two disjoint pair invariants from the four-loop banana cut and its first three derivatives at a single energy. We determine a Dirichlet limit at threshold, an independent beta limit after reweighting at high energy and the leading covariance in both regimes. Two overlapping rational certificates prove strict negative covariance of the reciprocal pair invariants at every energy above threshold. A generalised Stieltjes representation of the normalised cut for two to eight particles yields a proof that the five-particle absorptive part has exactly one maximum at equal masses. For arbitrary positive masses and any particle count we give a generalised Stieltjes representation in squared energy and determine both threshold radii. At fixed total mass the density is smallest at equal masses. We determine both sharp endpoints of the density ratio and its first high-energy correction. A convergent series with an explicit remainder recovers arbitrary positive masses on either bank of the cut. We also derive a boundary characterisation of the equal-mass amplitude and a bilinear identity for a Mahler measure.
\end{abstract}
\maketitle

\section{Introduction}
The absorptive part of a scalar four-loop banana in two space-time dimensions is proportional to five-particle phase space. A single function of the squared energy $T$ thus gives the total weight of a continuum of configurations. We ask which differential distributions one can recover from this inclusive quantity. For disjoint invariant masses of pairs the answer at equal masses uses only the cut and its first three derivatives at the given energy. Theorem~\ref{joint} expresses all joint moments through a mass variation and bounds the error for Lipschitz observables. Theorem~\ref{pairlimits} identifies two different limiting distributions and determines the leading covariance at both ends of the energy range. Theorem~\ref{covariance} proves strict negativity for all energies by joining the threshold expansion to a logarithmic expansion obtained from Mellin poles.

The physical normalisation is given in \eqref{phasenorm} and \eqref{disperse}. We take labelled particles of unit mass unless indicated otherwise. The threshold at $T=25$ is the lower edge of a cut with exactly one maximum, at $T=99.4642037632773\ldots$ by Theorem~\ref{peak}. We also give a convergent reconstruction at arbitrary positive masses, including the real part of the amplitude on the cut. The equal-mass function is selected by regularity at three points and the source term in its differential equation. This makes the procedure independent of tabulated boundary values. The phase-space results concern specified scalar weights in $1+1$ dimensions. Comparison to a measured process requires a model for its matrix element.

\subsection{Background and organisation}
The configuration-space analysis of massive sunset graphs and phase space goes back to Groote, Körner and Pivovarov \cite{GKP}. For the differential equations, Bessel representations and geometry of banana amplitudes, see \cite{BS,Van,BF,BD,Zhou,ZW}. Bloch, Kerr and Vanhove \cite{BKV} gave a regulator construction for the three-loop integral. Here an explicit bilinear formula for a Mahler measure follows from the fourth-order equation. We specify which conclusions about its coordinate symbol follow from residues.

Groote and Pivovarov \cite{GP} developed threshold expansions for massive spectral densities, and Bashir, Delbourgo and Roberts \cite{BDR} analysed the leading mass dependence in general dimension. Kreimer \cite{Kreimer} treats recursive phase space and dispersion at general loop order. Ditsch, Henn and Raman \cite[\S3, in particular Eqs.~(3.7)--(3.9)]{DHR} use the sign of a discontinuity to represent Euclidean integrals by positive measures. We take the massive density on the physical cut, divide by its threshold power and construct a second positive measure in the excess energy. A separate construction works at all particle counts in squared energy. These two representations bound the threshold moments in their respective variables. On the compact side, Borwein, Straub, Wan and Zudilin \cite{BSWZ} study the walk densities and their relations to Mahler measures. Lemma~\ref{wick} matches the outer walk interval to the threshold germ of the massive density. The analogous three-loop geometry and the role of the inhomogeneous term are discussed in \cite{PG15,PG17}. The four-particle inversion problem in \cite{PG26} concerns continuation past the first compact saddle. The high-energy argument here uses only the ordering of real rapidities.

Existing arbitrary-mass equations \cite{BF,MMS} are essential background for our reconstruction. Our method varies the masses from a symmetric point, determining every transverse derivative from a scalar energy function and controlling continuation by a strip estimate. The following diagram separates the two inputs, shown with dashed outlines, from their consequences.

\begin{center}
\begin{tikzpicture}[x=46mm,y=16mm]
\node[outside] (a) at (0,0) {Bessel equations\\and scaling};
\node[outside] (b) at (1,0) {Recursive\\phase space};
\node[inside] (c) at (2,0) {Threshold\\normalisation};
\node[inside] (d) at (0,-1) {Equal-mass\\derivatives};
\node[result] (e) at (1,-1) {Disjoint pair\\distributions};
\node[result] (f) at (2,-1) {Positive moments\\and peak};
\draw[arr] (a)--(d);
\draw[arr] (b)--(c);
\draw[arr] (b)--(e);
\draw[arr] (d)--(e);
\draw[arr] (c)--(f);
\end{tikzpicture}
\end{center}
We write $\mathcal J h(t)=(h(t+i0)-h(t-i0))/(2\pi i)$ for a normalised jump and $\CT$ for a Laurent constant term.

\section{The equal-mass banana and its source}\label{banana}
Take five unit masses in space-time dimension two. Write $t_0=1$ and put
\[
 R(t)=\Big(\sum_{j=0}^4 t_j\Big)\Big(\sum_{j=0}^4 t_j^{-1}\Big),\qquad
 \Ical(T)=\int_{\R^4}\frac{dy}{R(e^y)-T},\qquad
 P(T)=\E_\theta\frac1{R(e^{i\theta})-T}.
\]
The expectation is the uniform average over the four-torus. The external momentum squared is denoted by $T$. On the torus $0\le R\le25$. On the positive orthant $R\ge25$ and $R\ge e^{\max y_j-\min y_j}$ with $y_0=0$. Thus $\Ical$ is holomorphic off $[25,\infty)$ and $P$ is holomorphic off $[0,25]$.

The Vanhove operator \cite{Van,Zhou,BF} takes the following formally self-adjoint form, with primes denoting $T$-derivatives,
\begin{equation}\label{LB}
 \begin{split}
 L_B f&=(p f'')''+(q f')'+(T-5)f,\\
 p&=T^2(T-1)(T-9)(T-25),\qquad q=T(5T^2-98T+285).
 \end{split}
\end{equation}
The normalisations are $L_B\Ical=-120$ and $L_BP=0$. For $\Ical=\sum b_nT^n$ and $b_{-1}=0$, the first equation reads
\begin{equation}\label{rec}
 A_n b_n-B_n b_{n+1}+C_n b_{n+2}-n^4 b_{n-1}=120\,\bb_{n=0},
       \qquad n\ge0,
\end{equation}
where
\begin{align*}
 A_n&=35n^4+70n^3+63n^2+28n+5,\\
 B_n&=(n+1)^2(259(n+1)^2+26),\qquad C_n=225(n+1)^2(n+2)^2 .
\end{align*}

\subsection{Verification of the source}
Two gamma integrals for the factors of $R^{-n-1}$ give
\[
 b_n=\frac{16M_{2n+2}}{4^n n!^2},\qquad
 M_s=\int_0^\infty u^{s-1}K_0(u)^5\,du .
\]
In fact each $y_j$ integration gives $2K_0(2\sqrt{ab})$ for Laplace parameters $a,b>0$. After setting $u=2\sqrt{ab}$, the last integration in $da/a$ gives the fifth Bessel factor. Positivity justifies the changes of order.

Let $D_u=u\,d/du$, $J_0=1$, $J_1=D_u$ and $J_k=D_uJ_{k-1}-(k-1)(7-k)u^2J_{k-2}$. The symmetric power recurrence of \cite{BS} gives $J_6(f^5)=0$ whenever $D_u^2f=u^2f$. Indeed for $k\le5$ one obtains $J_k(f^5)=5!f^{5-k}(D_uf)^k/(5-k)!$ by induction. Write $J_6=\sum_{j=0}^3 u^{2j}Q_j(D_u)$. Then
\begin{align*}
 Q_0(v)&=v^6,\qquad Q_1(v)=-35(v+1)^4-42(v+1)^2-3,\\
 Q_2(v)&=259(v+2)^2+104,\qquad Q_3(v)=-225 .
\end{align*}
Integrating by parts gives $\sum_j Q_j(-s-2j)M_{s+2j}=0$ for $s>0$. Boundary terms vanish by logarithmic growth at zero and exponential decay at infinity. Setting $s=2n$ gives \eqref{rec} for $n\ge1$. As $s\to0^+$ the term $s^6M_s$ tends to $5!$ since $K_0(u)=-\log u+O(1)$. The other terms tend to $-5b_0+285b_1-900b_2$, which fixes the sign of the source. Finally,
\[
 I_0(u)^5=\sum_{n\ge0}\frac{D_n}{4^n n!^2}u^{2n},\qquad
 D_n=\CT(R^n)=\sum_{|\nu|=n}\binom{n}{\nu_0,\ldots,\nu_4}^{\!2}.
\]
Substitution of $P=-\sum D_nT^{-n-1}$ into \eqref{LB} gives the homogeneous equation, since the coefficient of $T^{-k}$ for $k\ge1$ is
$-4^k(k-1)!^2[u^{2k}]J_6(I_0^5)/64$ and the constant term vanishes.

\section{Boundary reconstruction by a contraction}\label{contraction}
The recurrence \eqref{rec} leaves two arbitrary initial coefficients $b_0,b_1$. For every choice it produces a series with positive radius of convergence, since the ratios of the remaining coefficients to $C_n$ are bounded. The two additional regularity conditions at the pseudothresholds determine those constants.

\begin{theorem}\label{unique}
The germ of $\Ical$ at zero is the unique solution of $L_B y=-120$ holomorphic at zero and continuing holomorphically along the real segment through $1$ and $9$. Equivalently one may require the Taylor series at zero to have radius greater than $9$. The coefficients are the fixed point of a rational affine contraction of norm at most $97/100$ in its linear part.
\end{theorem}
\begin{proof}
The regularity assumptions imply radius at least $25$. The only possible finite singularities in the open disk of radius $25$ are $0,1,9$. Small loops about these points, joined to a base point by paths close to the specified segment, generate the fundamental group of the punctured disk. They fix the germ by regularity. The asserted radius follows by continuation and removal of the punctures.

Put
\[
       w_n=\frac{16^{-n}}{\binom{n+3}3},\qquad
       \|b\|=\sup_n |b_n|/w_n .
\]
All solutions of the indicated radius have finite norm. Solving \eqref{rec} for $b_n$ gives $b=d+K b$, with $d_0=24$, $d_n=0$ for $n>0$. After the change of weights the sum of absolute values in row $n$ of $K$ is
\[
 r_n=\frac1{A_n}\left(16n^3(n+3)
    +\frac{(n+1)B_n}{16(n+4)}
    +\frac{(n+1)(n+2)C_n}{256(n+4)(n+5)}\right).
\]
The polynomial $256(n+4)(n+5)A_n(97-100r_n)$ has value $23200$ at zero. At $n=1+v$ its coefficients in ascending order are
\[
 14163360,\quad24946192,\quad11328520,\quad1994844,\quad
 1884076,\quad434340,\quad22620 .
\]
All are positive. Hence $\|K\|\le97/100$, proving uniqueness and $\|b\|\le24/(1-0.97)=800$. The integral provides existence.
\end{proof}

\begin{corollary}\label{bounds}
For $N\ge5$ solve the first $N+1$ rows setting all entries beyond $N$ equal to zero. The rational solution $b^{[N]}$ extended by zero satisfies
\begin{equation}\label{bound}
 \|b-b^{[N]}\|\le E_N=
 \frac{97}3\,800\binom{N+4}3\left(\frac{16}{25}\right)^{N+1}.
\end{equation}
For $y_N(T)=\sum b_n^{[N]}T^n$, $j\ge0$ and $|T|<16$ this gives
\[
  |\Ical^{(j)}(T)-y_N^{(j)}(T)|
       \le E_N\,\frac{16 j!}{(16-|T|)^{j+1}} .
\]
\end{corollary}
\begin{proof}
The integral implies $0<b_n\le b_0/25^n$. By the ratio of successive terms the true tail starting at $N+1$ has norm at most $800\binom{N+4}3(16/25)^{N+1}$. Its contribution to the retained rows has norm at most $0.97$ times this bound. The inverse of the finite system has norm at most $1/(1-0.97)$. This proves \eqref{bound}. Differentiating the geometric majorant using $w_n\le16^{-n}$ gives the second assertion.
\end{proof}

One may start the backward recursion with a provisional entry of one at $N$ and zeros at $N+1,N+2$, then use rows $N,\ldots,1$ and fix the scale with row zero. The residual left side in row zero before scaling cannot be zero by the finite contraction. This uses no previously evaluated period. Even without the integral estimate, a finite vector $v$ has the a posteriori bound $\|v-b\|\le\|v-d-Kv\|/(1-0.97)$ with a residual of finite support.

\begin{table}[htbp]
\centering
\caption{Rational enclosures from \eqref{bound} with $N=280$. The absolute error of each entry is less than $10^{-24}$.}\label{table}
\begin{tabular}{lr}
\toprule
Quantity & Certified value\\
\midrule
$\Ical(0)$ & $39.945588011996245698944028$\\
$\Ical'(0)$ & $0.294696107418275131390303$\\
$\Ical(1)$ & $40.245121901930582126479818$\\
$\Ical(9)$ & $43.077235766324098686676565$\\
\bottomrule
\end{tabular}
\end{table}

\section{The physical cut and the compact density}\label{cut}
We turn to the discontinuity of the banana. We first allow $n\ge2$ labelled particles in $1+1$ dimensions, with positive masses $m_1,\ldots,m_n$. Let
\[
 d=n-1,\quad \nu=d/2,\quad M=\sum_i m_i,\quad m_*=\min_i m_i,
 \quad R_m(y)=\left(\sum_i m_i e^{y_i}\right)\left(\sum_i m_i e^{-y_i}\right)
\]
with $y_n=0$. Define $\rho_m$ as the density of the image of Lebesgue measure on $\R^d$ under $R_m$. Denote the density of $R_m(i\theta)$ for uniform angles by $k_m$. It is the squared-length density of an independent planar walk with step lengths $m_i$. A common rotation fixes the last angle to zero.

\subsection{Normalisation of the phase space}
Use $P_0=(\sqrt T,0)$, $p_i=(m_i\cosh y_i,m_i\sinh y_i)$ and the convention without a symmetry factor,
\begin{equation}\label{phasenorm}
 \Phi_n(T)=\int(2\pi)^2\delta^{(2)}(P_0-\textstyle\sum p_i)
       \prod_i\frac{dp_i^1}{(2\pi)\,2p_i^0}
      =\frac{2(2\pi)^2}{(4\pi)^n}\rho_m(T).
\end{equation}
Indeed the single-particle measure is $dy_i/(4\pi)$. In relative rapidities and one common boost, the total two-momentum is $(\sqrt{R_m}\cosh b,\sqrt{R_m}\sinh b)$. The change of variables has Jacobian one, since $b$ is the last rapidity plus a function of the relative coordinates. Integrating the two delta functions in $b$ leaves $2\delta(T-R_m)$. The density is positive and real analytic on $T>M^2$. In fact $R_m$ is proper and strictly convex with minimum at zero. Polar coordinates give a unique radius on each ray, real analytic in $T$ by the implicit function theorem and locally uniform over the sphere.

For the unit masses at $n=5$ write $\rho=\rho_m$, $k=k_m$. Then
\begin{equation}\label{disperse}
 \Ical(T)=\int_{25}^\infty\frac{\rho(v)}{v-T}\,dv,\qquad
 \mathcal J\Ical(T)=\rho(T)\quad(T>25),\qquad
 \Phi_5(T)=\frac{\rho(T)}{128\pi^3}.
\end{equation}
The first identity follows from the definition and the second by Cauchy inversion, with $\Im\Ical(T+i0)=\pi\rho(T)$. The source has zero jump, so $L_B\rho=0$ there. Analyticity of the local density justifies the two local continuations and differentiation of their difference.

\subsection{Matching the two thresholds}
Define a normalised cut $H_m$ in the excess centre-of-mass energy $e=\sqrt T-M$ by
\begin{equation}\label{cutnorm}
 \rho_m((M+e)^2)=C_m e^{\nu-1}H_m(e),\qquad
 C_m=\frac{\pi^\nu(2M)^{\nu-1}}
                {\Gamma(\nu)\sqrt{M^{n-2}\prod_i m_i}} .
\end{equation}

\begin{lemma}\label{wick}
The germ $H_m$ is analytic at zero, with $H_m(0)=1$. It continues along $-2m_*<e<0$, where
\[
      (2\pi)^d k_m((M-u)^2)=C_m u^{\nu-1} H_m(-u),
            \qquad 0<u<2m_* .
\]
\end{lemma}
\begin{proof}
The quadratic part at the minimum is
\[
      y^\top Q y=\sum_{i<j}m_im_j(y_i-y_j)^2,\qquad
      Q=M\,{\rm diag}(m_1,\ldots,m_d)-m'm'^\top ,
\]
where $m'$ is the column of the first $d$ masses. Its determinant is $M^{n-2}\prod m_i$ by the rank-one determinant formula. In a neighbourhood of zero write $R_m(y)-M^2=y^\top Q(y)y$ with $Q(y)$ symmetric, even and analytic, by integrating the Hessian. The analytic positive square root near $Q(0)=Q$ gives odd local coordinates $v=Q(y)^{1/2}y$ with $R_m-M^2=v^\top v$. Their inverse has even Jacobian $J(v)$, with $J(0)=(\det Q)^{-1/2}$. At imaginary arguments the same substitution sends real $\theta$ to real $w=v(i\theta)/i$ with inverse Jacobian $J(iw)$ and $M^2-R_m(i\theta)=|w|^2$.

For $t>0$ small the density at $M^2+t$ is $\pi^\nu t^{\nu-1}/\Gamma(\nu)$ times the spherical average of $J(\sqrt t\,\cdot)$. The compact density at $M^2-t$ has the same formula with $J(i\sqrt t\,\cdot)$ and a factor $(2\pi)^{-d}$. Both extrema are unique. The averaged series is analytic in $t$ and the two series are interchanged by $t\mapsto-t$ after removing the powers. Substitution of $t=2Me+e^2$ on the first side yields \eqref{cutnorm} and the asserted germ identity.

If the vector sum of the steps is nonzero at a critical point of its squared length, differentiating in the angles shows that all steps are parallel to the sum up to signs. Any shorter critical length is at most $M-2m_*$. The compact density is analytic on the intervening interval by the analytic flow of the gradient divided by its squared norm, uniformly on compact level sets. This gives the continuation.
\end{proof}

\subsection{An integrated inequality at every loop order}
A positive formula for the cumulative phase space will supply a differentiated integral for the density at arbitrary particle count.

\begin{proposition}\label{alln}
For every positive mass vector the function
\[
             t^{-\nu}\int_{M^2}^{M^2+t}\rho_m(v)\,dv
\]
is completely monotone for $t>0$.
\end{proposition}
\begin{proof}
Let $U(a)$ be the density of $\sum_i m_i(\cosh y_i-1)$ with all $n$ rapidities free and with product Lebesgue measure. Substitution of the individual energies gives
\[
 U(a)=2^n a^{n/2-1}\int_{\sum z_i=1,\ z_i>0}
       \prod_i z_i^{-1/2}(2m_i+az_i)^{-1/2}\,dz_1\cdots dz_{n-1}.
\]
On the other hand integration of the common boost gives, with $a(t)=\sqrt{M^2+t}-M$,
\[
 U(a(t))=2\int_0^t\frac{\rho_m(M^2+u)}{\sqrt{t-u}}\,du .
\]
Integrate once more against $(t-u)^{-1/2}$. The two square-root kernels convolve to the constant $\pi$, giving
\[
 t^{-\nu}\int_{M^2}^{M^2+t}\rho_m(v)\,dv
  =\frac{1}{2\pi}\int_0^1\frac{r^{n/2-1}}{\sqrt{1-r}}\,
             \frac{U(a(tr))}{(tr)^{n/2-1}}\,dr .
\]
In the first formula the additional factor after division is
$(a(t)/t)^{n/2-1}=(2M+a(t))^{1-n/2}$. All the factors depending on $a(t)$ are completely monotone functions of $a(t)$. Since $a'$ is completely monotone, the chain rule to any order gives the same signs in $t$. Products and positive averages preserve the signs. Differentiation on compact intervals is justified by the integrable simplex weights.
\end{proof}

\section{Positive representations for the cut itself}\label{stcut}

Write $\mathcal S_\alpha[L]$ for the class of functions of the form
\[
 h(v)=\int_{[0,L]}(1+rv)^{-\alpha}\,d\mu(r),
      \qquad \alpha>0 ,
\]
where $\mu$ is a probability measure. These normalised generalised Stieltjes transforms are holomorphic off $(-\infty,-1/L]$ for $L>0$. They are completely monotone for $v\ge0$, meaning $(-1)^jh^{(j)}(v)\ge0$ for all $j\ge0$. Their Taylor coefficients divided by $(-1)^j(\alpha)_j/j!$ are the moments of $\mu$. Products add orders, since for positive $\alpha_j$ one has
\begin{equation}\label{feyn}
 \prod_j(1+r_jv)^{-\alpha_j}
   =\E\left(1+v\sum_j U_jr_j\right)^{-\sum_j\alpha_j},
 \qquad U\sim{\rm Dirichlet}(\alpha_1,\ldots,\alpha_k).
\end{equation}
Here the density on the unit simplex is proportional to $\prod_j U_j^{\alpha_j-1}$. The identity follows by multiplying gamma integrals and separating the radial variable. We can also raise the order by multiplying by a factor with $r_j=0$.

\subsection{Squared energy at every particle count}
We first derive a representation for $t=T-M^2$. This variable permits a second use of the Abel integral in Proposition~\ref{alln}. It differs from the linear excess $e=\sqrt T-M$ used in the next subsection.

\begin{theorem}\label{balanced}
For $n\ge2$ and all positive masses put
\[
 H_m^{\rm sq}(t)=\frac{(2M)^{\nu-1}}{C_m}\,
                       t^{1-\nu}\rho_m(M^2+t).
\]
Then
\[
 H_m^{\rm sq}\in\mathcal S_{n+2}
                 \left[\frac1{4m_*(M-m_*)}\right].
\]
In particular the normalised density is completely monotone in $t$.
\end{theorem}
\begin{proof}
For $n=2$ the two-body formula below gives exactly $(1+t/(4m_1m_2))^{-1/2}$. Let $n\ge3$. Differentiate the cumulative integral of Proposition~\ref{alln}. This applies $\nu+t\partial_t$ to the formula for the normalised cumulative integral. Fix a point of the simplex and $0<r<1$ in that formula. Write
\[
 y=\sqrt{1+rt/M^2}-1,\qquad b_i=\frac{2m_i}{Mz_i},
 \qquad b_*=\frac{2m_*}M .
\]
After positive factors independent of $t$ are suppressed, the integrand before differentiation is
\[
      F(y)=(2+y)^{1-n/2}\prod_i(y+b_i)^{-1/2}.
\]
We have $b_i\ge b_*$, $\sum_i z_i b_i=2$ and $t\partial_t y=y(2+y)/(2(1+y))$. Consequently
\begin{equation}\label{Abelpositive}
 \frac{4(\nu+t\partial_t)F}{F}
     =\frac1{1+y}\left(\sum_i b_i\frac{2+y}{y+b_i}-2\right).
\end{equation}
We express the differentiated integrand as a positive mixture of products of inverse powers of $y+b$ with $b\ge b_*$, of total order at most $n+2$. The starting factor $F$ has order $n-1$.

Write $L_i=(2+y)/(y+b_i)$. If two $b_i$ are at least two, subtract one from each corresponding $b_i L_i$. Indeed for $b\ge2$,
\[
 \frac{b(2+y)/(y+b)-1}{1+y}
 =\frac{b(b-2)}{(b-1)(y+b)}+\frac1{(b-1)(1+y)}.
\]
All remaining terms are positive products since $L_i/(1+y)=(1+1/(1+y))/(y+b_i)$.

Otherwise exactly one $b_h$ exceeds two. Choose two other indices, denoted by $1,2$, and set $A=(b_h-2)/(y+b_h)$ and $\lambda=(b_1+b_2)/2$. The bracket on the right of \eqref{Abelpositive} equals
\[
 A(y+\lambda)+\sum_{i=1,2} b_i(L_i-A/2)
                +\sum_{i\ne1,2,h}b_i L_i .
\]
For the middle sum use
\[
 L_i-A/2=\tfrac12 L_i+\frac{2-b_i}{2(y+b_i)}
                         +\tfrac12 L_h .
\]
After division by $1+y$ these terms have the required form. In the first term combine $y+\lambda$ with two factors in $F$. For $b_1\le b_2$ one has
\[
 \frac{y+\lambda}{\sqrt{(y+b_1)(y+b_2)}}
 =1+\frac1\pi\int_{b_1}^{b_2}
           \frac{\sqrt{(s-b_1)(b_2-s)}}{(y+s)^2}\,ds.
\]
For instance substitute $s=\lambda+(b_2-b_1)\cos\theta/2$ and integrate by parts. Thus removing the two half-powers and inserting this factor, $A$ and $(1+y)^{-1}$ gives order at most $(n-1)-1+2+2=n+2$.

Normalise each product at zero and apply \eqref{feyn} with any missing order assigned to rate zero. The result is a mixture of constants and $(b/(y+b))^{n+2}$ with $b\ge b_*$. To return to $t$, put $q=rt/M^2$. Direct integration gives
\begin{align*}
 \frac1{\sqrt{1+q}+b-1}
  &=\frac1{\sqrt{1+q}+|b-1|}
       +\begin{cases}2(1-b)/(q+b(2-b)),&0<b<1,\\ 0,&b\ge1,\end{cases}\\
 \frac1{\sqrt{1+q}+|b-1|}
  &=\frac1\pi\int_1^\infty
    \frac{\sqrt{s-1}\,ds}{(s-1+(b-1)^2)(s+q)} .
\end{align*}
The last formula follows by $s=1+v^2$ and partial fractions. As $b_*\le1$, all rates in $t$ are at most $1/(M^2 b_*(2-b_*))$. Thus $b/(y+b)$ has order one. Apply \eqref{feyn} to $n+2$ copies. Integration of the positive normalised products completes the proof, since \eqref{cutnorm} gives $H_m^{\rm sq}(0)=1$ and differentiation is justified as in Proposition~\ref{alln}.
\end{proof}

\begin{corollary}\label{radii}
For every positive mass vector the exact Taylor radii at zero of $H_m^{\rm sq}(t)$ and $H_m(e)$ are respectively
\[
                   4m_*(M-m_*) \quad\text{and}\quad 2m_* .
\]
The measure of Theorem~\ref{balanced} has full support in its stated interval.
\end{corollary}
\begin{proof}
Suppose $n\ge3$ and take $m_i=m_*$. Let $z_i$ approach one through the open simplex. Then $b_i$ approaches $b_*<1$ and every other $b_j$ eventually exceeds two. In the first case of \eqref{Abelpositive} leave the term $b_iL_i$ intact. This gives positive mass to a product with the factor $(y+b_i)^{-1}$. The Dirichlet averaging in \eqref{feyn} assigns this factor weight arbitrarily close to one with positive probability, so $b$ in the resulting mixture can be arbitrarily close to $b_*$. In the substitution back to squared energy the isolated term for $b<1$ gives an atom of positive weight at rate $r/(M^2 b(2-b))$. Taking this term in all $n+2$ copies leaves the rate unchanged. Every open interval in $0<r<1$ has positive measure. This proves full support. For $n=2$ it follows from the explicit half-power and the order-raising identity \eqref{feyn}.

The $k$th roots of the moments therefore tend to the maximal rate. The Taylor radius follows from the binomial expansion. The negative endpoint of the slit must be singular since every other point of the Taylor circle is regular. Finally
\[
 H_m(e)=(1+e/(2M))^{\nu-1}H_m^{\rm sq}(e(2M+e)).
\]
For $|e|<2m_*$, a nonreal $e$ gives nonreal squared excess since $M+\Re e>0$. Real $e$ in this range avoids the slit too. At $e=-2m_*$ the inner map is locally invertible unless $2m_*=M$. In that exceptional two-particle case the explicit square root gives a simple pole after substitution.
\end{proof}

\subsection{Linear excess energy}
The Euclidean dispersion integral in \eqref{disperse} is Stieltjes in $-T$. Positivity of its spectral measure alone gives no alternating derivative inequalities for the measure's density. We obtain such inequalities by factoring the phase space before integrating.

\begin{theorem}\label{stieltjes}
For $2\le n\le8$ and arbitrary positive masses,
\[
                       H_m\in\mathcal S_\alpha[1/(2m_*)].
\]
At $n=2$ take $\alpha=3/2$. For $3\le n\le8$ group the particles into $\lfloor n/2\rfloor$ disjoint pairs and possibly one singleton. If $j$ pairs have unequal masses one may take
\[
          \alpha=\tfrac32(n-1)-\lfloor n/2\rfloor+2j.
\]
In particular the five-particle cut with unit masses has a representation of order four. In that representation the support is the full interval $[0,1/2]$.
\end{theorem}

\begin{proof}
Split the particles recursively into two groups, using a rooted binary tree. At any join let the two invariant lengths be $a,b$ and let $r$ be the joined length. The difference of the two group boosts, say $v$, gives $r^2=a^2+b^2+2ab\cosh v$. The measure in the new relative rapidity is $dv$, by the unit Jacobian argument of \eqref{phasenorm}. Thus joining two groups contributes the kernel
\[
       \frac{2\,\bb_{r>a+b}}
       {\sqrt{(r-a-b)(r+a+b)(r+a-b)(r-a+b)}} .
\]
It is integrated against the two daughter densities in $da^2,db^2$, using point masses for leaves. This is the two-dimensional form of recursive phase-space splitting \cite{Kreimer}.

Write $M_v$ for the sum of the masses below an internal vertex $v$, $r_v$ for its invariant length, and set $r_v=M_v+e x_v$, with $x_{\rm root}=1$ and $x_v=0$ at leaves. For children $l,r$ put $d_v=x_v-x_l-x_r$. The $n-1$ nonnegative gaps $d_v$ sum to one and the substitution from the nonroot $x_v$ to the corresponding gaps is triangular with determinant one. The factor $r_v-r_l-r_r$ equals $e d_v$, while $d(r_v^2)=2e r_v\,dx_v$ at each nonroot internal vertex. The resulting power of $e$ is $n-2-(n-1)/2=\nu-1$.

Consequently, after normalising at zero by Lemma~\ref{wick}, $H_m(e)$ is the Dirichlet average with all parameters $1/2$ on these gaps of the expression
\begin{equation}\label{tree}
 \frac{\prod_{v\ {\rm internal},\, v\ne{\rm root}}(1+e x_v/M_v)}
 {\prod_{v\ {\rm internal}}
         \sqrt{(1+e A_v)(1+e B_v)(1+e C_v)}} ,
\end{equation}
where
\[
   A_v=\frac{x_v+x_l+x_r}{2M_v},\qquad
   B_v=\frac{x_v+x_l-x_r}{2M_l},\qquad
   C_v=\frac{x_v-x_l+x_r}{2M_r}.
\]
All rates lie in $[0,1/(2m_*)]$. For example, if $l$ is a leaf, $x_l=0$ and $x_v-x_r\le1$. Otherwise $M_l\ge2m_*$ and the numerator of $B_v$ is at most two. This also proves the assertion for $n=2$ by \eqref{feyn}.

For $n=3,\ldots,8$ use the following sizes at the root, respectively,
\[
           (2,1),\ (2,2),\ (4,1),\ (4,2),\ (4,3),\ (4,4).
\]
Split fours as $2+2$ and threes as $2+1$. We absorb every numerator in \eqref{tree} by a disjoint pair of denominator factors.

At a nonroot vertex joining two leaves of masses $a\le b$, put $u=e x_v$. The numerator combined with the $B_v,C_v$ factors gives
\[
  \frac{2\sqrt{ab}}{a+b}\frac{u+a+b}{\sqrt{(u+2a)(u+2b)}} .
\]
This is one for $a=b$. For $a<b$ it has order two by the identity
\[
  \frac{u+a+b}{\sqrt{(u+2a)(u+2b)}}
    =1+\frac1\pi\int_{2a}^{2b}
        \frac{\sqrt{(t-2a)(2b-t)}}{(u+t)^2}\,dt .
\]
Indeed substituting $t=a+b+(b-a)\cos\theta$ gives the same integral with denominator $u+t$ as $\pi(u+a+b-\sqrt{(u+2a)(u+2b)})$ before dividing by $\pi$. Differentiate in $u$. The constant term is an atom at zero and all rates $x_v/t$ satisfy the required bound.

Every remaining nonroot internal vertex $v$ is a child of the root. Write $a=x_v/M_v$. Of $B_v,C_v$ at least one is at least $a$, since their weighted average with weights $M_l,M_r$ is $a$. Also the rate at the root corresponding to $v$ is at least $a$, since $x_{\rm root}\ge x_v+x_{\rm sibling}$. These choices use no factor twice. Denoting the two selected rates by $b,c$, apply \eqref{feyn} to obtain
\[
 \frac{1+ae}{\sqrt{(1+be)(1+ce)}}=\E\frac{1+ae}{1+De},
       \qquad \min(b,c)\le D\le\max(b,c).
\]
The last ratio is the convex combination of $1$ and $(1+De)^{-1}$ with weights $a/D,1-a/D$ for $D>0$, and is one for $D=0$. Thus this operation preserves the combined order one of the two factors. Starting from $3(n-1)/2$, each leaf pair removes one and each unequal pair adds back two. Positive averaging and \eqref{feyn} prove the formula.

For five unit masses the root joins a four and a singleton. The unused root rate for the singleton is $(1-x_{\rm four})/2$. It ranges over $(0,1/2)$ with positive probability on every open subinterval. In \eqref{feyn} the Dirichlet weight of this factor can be arbitrarily close to one with positive probability. This proves full support.
\end{proof}

By Lemma~\ref{wick} the corresponding normalised compact density has positive Taylor coefficients in the inward distance $u$ when the representing measure charges positive rates. For five unit masses the full support here gives another proof of the radius two in Corollary~\ref{radii}. This relates the mass threshold at length five to the next critical walk length three.

\section{The maximum of the five-particle phase space}\label{maximum}
Return to five unit masses. Put $c=\pi^2/(5\sqrt5)$, $e=\sqrt T-5$ and $H=H_m$. Thus
\[
      \rho(T)=10c\,e H(e), \qquad H\in\mathcal S_4[1/2].
\]
The threshold expansion alone has radius two in $e$. A change of variable using the support of the measure gives bounds along the whole physical cut. The resulting coefficient signs also determine how often the absorptive part changes direction.

\begin{theorem}\label{peak}
The functions $\rho(T)$, $\Phi_5(T)$ and $\Im\Ical(T+i0)$ increase strictly from threshold to a common maximum point $T_*$, then decrease strictly on $(T_*,\infty)$. The point is nondegenerate. Its location and the maximum density satisfy
\[
 \begin{aligned}
  T_* &=99.464203763277301631593209\ \pm10^{-24},\\
  \rho(T_*)&=11.163703883670163751662998\ \pm10^{-24}.
 \end{aligned}
\]
\end{theorem}
The proof uses a finite calculation over $\Q$. We give the recurrences, the sign tests and the remainder estimates to make this part independently reproducible.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.55cm,y=.34cm,font=\small]
\foreach \y in {3,6,9,12}{
  \draw[black!14] (0,\y)--(20,\y);
  \node[left] at (0,\y) {$\y$};}
\foreach \a/\b in {0/5,5/10,10/15,15/20,20/25}{
  \draw (\a,0)--(\a,-.2) node[below] {$\b$};}
\node[left] at (0,0) {$0$};
\draw[-{Stealth[length=1.8mm]}] (0,0)--(21,0) node[right] {$\sqrt T$};
\draw[-{Stealth[length=1.8mm]}] (0,0)--(0,13.3) node[above] {$\rho(T)$};
\draw[densely dashed,black!55] (4.973174,0)--(4.973174,11.163704);
\draw[citeblue,line width=1.05pt,line join=round] plot coordinates {(0,0.00000) (0.25,2.00227) (0.5,3.65119) (0.75,5.01540) (1,6.14782) (1.25,7.08989) (1.5,7.87443) (1.75,8.52774) (2,9.07110) (2.25,9.52185) (2.5,9.89427) (2.75,10.20014) (3,10.44929) (3.25,10.64995) (3.5,10.80903) (3.75,10.93238) (4,11.02496) (4.25,11.09100) (4.5,11.13413) (4.75,11.15745) (5,11.16362) (5.25,11.15496) (5.5,11.13346) (5.75,11.10085) (6,11.05865) (6.25,11.00816) (6.5,10.95052) (6.75,10.88674) (7,10.81770) (7.25,10.74417) (7.5,10.66681) (7.75,10.58623) (8,10.50294) (8.25,10.41741) (8.5,10.33004) (8.75,10.24119) (9,10.15117) (9.25,10.06026) (9.5,9.96871) (9.75,9.87673) (10,9.78451) (10.25,9.69222) (10.5,9.60001) (10.75,9.50801) (11,9.41633) (11.25,9.32508) (11.5,9.23433) (11.75,9.14417) (12,9.05467) (12.25,8.96587) (12.5,8.87784) (12.75,8.79061) (13,8.70422) (13.25,8.61870) (13.5,8.53408) (13.75,8.45038) (14,8.36761) (14.25,8.28580) (14.5,8.20494) (14.75,8.12506) (15,8.04615) (15.25,7.96821) (15.5,7.89126) (15.75,7.81528) (16,7.74028) (16.25,7.66626) (16.5,7.59320) (16.75,7.52111) (17,7.44997) (17.25,7.37978) (17.5,7.31053) (17.75,7.24221) (18,7.17481) (18.25,7.10832) (18.5,7.04274) (18.75,6.97804) (19,6.91423) (19.25,6.85129) (19.5,6.78920) (19.75,6.72796) (20,6.66755)};
\fill[linkred] (4.973174,11.163704) circle[radius=2pt];
\draw[black!60] (5.18,11.36)--(7,13) node[right,black] {$\sqrt{T_*}=9.973174\ldots$};
\end{tikzpicture}
\caption{Density for five unit masses against centre-of-mass energy. The curve joins samples from \eqref{accel} at spacing $1/4$. Theorem~\ref{peak} locates the maximum independently of the plot.}
\label{densityplot}
\end{figure}

\subsection{Starting the cut recurrence}
With $t=T-25$ write $\rho(25+t)=c\sum_{j\ge0}a_jt^j$. The initial values are
\begin{equation}\label{initcut}
                         a_0=0,\quad a_1=1,\quad a_2=-1/20.
\end{equation}
The first two follow from Lemma~\ref{wick}. To find the third use $y=Q^{-1/2}r\theta$ with $\theta$ uniform on the unit sphere in $\R^4$. The quartic term is
\[
 R_m(y)=25+r^2+r^4 V(\theta)+O(r^6),\qquad
 V(\theta)=\tfrac1{12}\sum_{i<j}\big((y_i-y_j)/r\big)^4 .
\]
For each of the ten differences the squared norm of the linear functional on $\theta$ is $2/5$, since $Q^{-1}=(I+\bb\bb^\top)/5$ with $\bb$ the all-ones column. Its fourth moment is $3(2/5)^2/(4\cdot6)$ by rotational symmetry. Hence $\E V=1/60$. The sublevel volume is $(c/2)t^2(1-2t\,\E V+O(t^2))$ by solving for $r^2$. Differentiation gives \eqref{initcut}.

Set $p_j=[t^j]p(25+t)$ and $q_j=[t^j]q(25+t)$ using \eqref{LB}. The coefficient at $t^k$ of $L_B\rho/c$ gives
\begin{equation}\label{cutrec}
\begin{split}
0={}&(k+2)(k+1)\sum_{j=1}^5 p_j(k+4-j)(k+3-j)a_{k+4-j}\\
 &+(k+1)\sum_{j=0}^3 q_j(k+2-j)a_{k+2-j}
              +20a_k+a_{k-1},
\end{split}
\end{equation}
for $k\ge0$ with negative subscripts zero. The multiplier of $a_{k+3}$ is $p_1(k+3)(k+2)^2(k+1)\ne0$. Substituting $t=e(10+e)$ gives $H(e)=\sum h_j^* e^j$ with $h_0^*=1$ and $h_1^*=-2/5$.

\subsection{A convergent series on the cut}
Let $r$ be distributed according to the measure of $H$, and write
\[
 w=\frac e{2+e},\quad
 m_j=\E(2r)^j=\frac{(-2)^jh_j^*}{\binom{j+3}3},
 \qquad A_j^*=\binom{j+3}3\E(1-2r)^j .
\]
Here $m_j$ denotes a moment only in this section. With $A^*(w)=\sum_{j\ge0}A_j^* w^j$ we have
\begin{equation}\label{accel}
          H(e)=(1-w)^4 A^*(w),\qquad
          \rho(T)=20c\,w(1-w)^3 A^*(w).
\end{equation}
Indeed $1+re=(1-(1-2r)w)/(1-w)$. The coefficients satisfy $0<A_j^*\le\binom{j+3}3$. Starting at index $J$ the tail of $A^*$ is bounded by
\begin{equation}\label{tail}
          \frac{\binom{J+3}3 w^J}{1-w(J+4)/(J+1)}
              \qquad\text{if }0\le w<(J+1)/(J+4).
\end{equation}
This follows from the ratio of successive terms of the majorant.

\begin{proof}[Proof of Theorem~\ref{peak}]
On $0<w<1$ the derivative in $w$ of $\rho(T)$ equals $20c(1-w)^2 B^*(w)$ with
\[
  B^*(w)=\sum_{j\ge0} b_j^* w^j,\qquad
  b_j^*=(j+1)A_j^*-(j+3)A_{j-1}^*,\qquad A_{-1}^*=0.
\]
For $N=280$ the rational sign certificate from \eqref{initcut}--\eqref{cutrec} is
\begin{equation}\label{signs}
 b_0^*=1,\qquad
 \min_{0\le j\le5}b_j^*>0,\qquad
 \max_{6\le j\le N}b_j^*<0 .
\end{equation}
For precision, the following finite instructions produce the certificate. Compute $a_0,\ldots,a_{N+1}$ as above. For $0\le j\le N$ take
\[
 h_j^*=\frac1{10}\sum_{l=\lceil(j+1)/2\rceil}^{j+1}
       \binom{l}{j+1-l}10^{2l-j-1}a_l.
\]
Start the array $v$ at $(m_0,\ldots,m_N)$. For $j=0,\ldots,N$ record $A_j^*=\binom{j+3}3 v_0$ and replace the array by $(v_i-v_{i+1})_{0\le i<N-j}$. This evaluates the reflected moments without any numerical quadrature. The function \texttt{peak} verifies \eqref{signs} by exact comparisons.

Consequently the first $N+1$ terms of $w(B^*)'-5B^*$ sum to at most $-5$. For all $j$,
\[
                     |b_j^*|\le (2j+1)\binom{j+3}3 .
\]
On $0\le w\le 5/6$ the absolute tail of $w(B^*)'-5B^*$ is bounded, with $J=N+1$, by
\[
 \frac{(J-5)(2J+1)\binom{J+3}3(5/6)^J}
 {1-\frac56\frac{J-4}{J-5}\frac{2J+3}{2J+1}\frac{J+4}{J+1}}
        <10^{-8}.
\]
Thus $B^*(w)/w^5$ is strictly decreasing on $(0,5/6]$.

It remains to exclude any return to positive derivative at high energy. Use ordinary polar coordinates $y=r\theta$ in the rapidities. For fixed $\theta$ put $S(r)=R_m(r\theta)$ and $u_{ij}=r|\theta_i-\theta_j|$, taking $\theta_5=0$. The contribution to $\rho(T)$ per unit solid angle is $r^3/S'(r)$ at $S(r)=T$. It decreases in $T$ when $rS''(r)>3S'(r)$. Since $S=5+2\sum_{i<j}\cosh u_{ij}$, the condition is
\[
       \sum_{i<j} f(\cosh u_{ij})>0,\qquad
       f(\cosh u)=u^2\cosh u-3u\sinh u .
\]
This function of $\cosh u$ is convex. Its first derivative is $u^2-3-u\coth u$, whose derivative in $u$, multiplied by $\sinh^2u$, equals $u\cosh(2u)-\tfrac12\sinh(2u)>0$ for $u>0$. The function extends continuously to $1$. When $T\ge225$, the mean of the ten cosines is $(T-5)/20\ge11>\cosh3$. Since $f(\cosh u)>0$ for $u\ge3$, Jensen's inequality proves strict decrease on every ray. Differentiation under the spherical integral is valid on compact subintervals of $T>25$.

The two regions meet at $T=225$, or $w=5/6$. Since $B^*(0)=1$, there is exactly one zero, and its derivative is negative. To locate it let
\[
       e_-=4.973174207005375559494284310588,\qquad
       e_+=e_-+10^{-30},\qquad w_\pm=e_\pm/(2+e_\pm).
\]
The truncated sums of $B^*$ at $w_-,w_+$ have respectively positive and negative signs even after allowing the absolute errors
\[
    \frac{(2J+1)\binom{J+3}3 w_\pm^J}
            {1-w_\pm\frac{2J+3}{2J+1}\frac{J+4}{J+1}} .
\]
These are the last two sign tests of the certificate. Squaring $5+e_\pm$ bounds $T_*$. In $10c\,e(1-w)^4 A^*(w)$ bound the increasing factors at the corresponding endpoints and the decreasing factor at the other endpoint, using \eqref{tail}. This gives the asserted intervals.
\end{proof}

\begin{table}[htbp]
\centering
\caption{The absorptive part and labelled phase space in \eqref{disperse}. All errors are less than $10^{-24}$.}\label{physical}
\begin{tabular}{rrr}
\toprule
$T$ & $\Im\Ical(T+i0)$ & $\Phi_5(T)$\\
\midrule
$36$ & $19.313947352306319579816480$ & $0.001549036256145970129633$\\
$49$ & $28.497692180973936702840192$ & $0.002285600017416679407788$\\
$100$ & $35.071539498238246527992807$ & $0.002812842204166988997944$\\
\bottomrule
\end{tabular}
\end{table}

With $J=281$, \eqref{tail} gives Table~\ref{physical}, including two points at or beyond the Taylor radius in $e$. For the random walk the radial density at length four is $8k(16)=80cH(-1)/(2\pi)^4$ by Lemma~\ref{wick}. Its value is
\[
                 p_5(4)=0.071526273438385562912612\ \pm10^{-24}.
\]
The same tail majorant at $w=1/2$ applies to the original expansion of $H(-1)$ because $m_j\le1$.

\section{Response to a change of masses}\label{mass}
The splitting formula gives a comparison at fixed total mass at every loop order. Its second variation can be expressed by two derivatives of the equal-mass cut. We keep the phase-space convention \eqref{phasenorm}.

\begin{theorem}\label{splitineq}
For any $n\ge2$, write $\bar m=M/n$ and $m^0=(\bar m,\ldots,\bar m)$. If $m\ne m^0$ and $T>M^2$ then
\begin{equation}\label{massbounds}
        1<\frac{\rho_m(T)}{\rho_{m^0}(T)}
                   <\left(\frac{\bar m^n}{\prod_i m_i}\right)^{1/2}.
\end{equation}
The upper bound is attained in the threshold limit. More generally, averaging any two unequal masses strictly decreases the density.
\end{theorem}
\begin{proof}
Join the chosen pair of masses $a,b$ first. At invariant mass squared $S$ of this pair, the ratio of the original two-particle kernel to the kernel with both masses $(a+b)/2$ is
\[
            \left(1-\frac{(a-b)^2}{S}\right)^{-1/2}.
\]
The range of integration and all remaining factors are unchanged. For $S>(a+b)^2$ this ratio lies strictly between one and $(a+b)/(2\sqrt{ab})$. This proves both inequalities for one averaging, including $n=2$ when $S=T$. Iterate by averaging the largest and smallest entries. The variance decreases by half the squared range at each step, so the sequence converges to $m^0$. The upper factors telescope as ratios of square roots of products. Continuity and the strict inequalities at the first step give \eqref{massbounds}. Formula \eqref{cutnorm} gives the threshold limit.
\end{proof}

\subsection{Sharpness at high energy}
Sorting the rapidities yields a uniform estimate for positive masses in compact sets. It also gives lower bounds on the orders in Section~\ref{stcut}.

\begin{theorem}\label{highmass}
For $n\ge2$ fixed, set $u=\log(T/(\prod_i m_i)^{2/n})$. As $T\to\infty$,
\begin{equation}\label{masslogs}
 \rho_m(T)=\frac{n(n-1)}{T}u^{n-2}\bigl(1+O(u^{-2})\bigr).
\end{equation}
The density decreases strictly for all sufficiently large $T$. Both assertions hold uniformly for $m$ in compact subsets of the positive orthant.
\end{theorem}
\begin{proof}
Choose one of the $n!$ orderings of the rapidities. Write $i,j$ for the indices of its smallest and largest entries. Since $y_n=0$, passing to the $n-1$ successive gaps has absolute Jacobian one, by summing gaps outwards from the fixed entry. Write the gaps as $w z_a$, with $w>0$ and $\sum_{a=1}^{n-1}z_a=1$. The resulting measure is $w^{n-2}\,dw\,dz$ with simplex volume $1/(n-2)!$. For $n=2$ use the point mass. At fixed $z$, $R_m$ increases strictly from $M^2$ to infinity by the cosh expansion. Write $R=R_m$ and denote its unique inverse in $w$ by $w(T,z)$. The contribution to $T\rho_m(T)$ is
\[
 \int \frac{w(T,z)^{n-2}}{\partial_w\log R(w(T,z),z)}\,dz .
\]
All exponents in $R$ are $a w$ with $-1\le a\le1$, and the term for the extreme pair is $m_i m_j e^w$. Hence $w=u+O(1)$ uniformly. Moreover,
\[
 R=m_i m_j e^w(1+D),\qquad
 0\le D\ll e^{-w z_1}+e^{-w z_{n-1}} .
\]
Indeed each other term misses at least one extreme gap. For $k=1,2$,
\[
 |\partial_w^k D|\ll w^{-k}(e^{-w z_1/2}+e^{-w z_{n-1}/2}),
\]
by bounding $(w(1-a))^k e^{-w(1-a)/2}$. In particular $\partial_w\log R=1+O(1/w)$ and $\partial_w^2\log R=O(w^{-2})$ uniformly. The logarithmic derivative in $w$ of $w^{n-2}/R_w$ is therefore $-1+O(1/w)$, proving eventual decrease.

At $w=w(T,z)$ each displayed exponential has simplex integral $O(1/u)$, by integrating over one gap, or directly for $n=2$. It follows that $w$ differs from $u_{ij}=\log(T/(m_i m_j))$ by $O(1/u)$ in $L^1(dz)$, and $(\partial_w\log R)^{-1}$ differs from one by $O(1/u^2)$ in the same norm. Thus the contribution is
\[
 \frac{u_{ij}^{n-2}}{(n-2)!}+O(u^{n-4}).
\]
The average of $u_{ij}$ over all orderings equals $u$, and all differences $u_{ij}-u$ are bounded. Expanding the integer power cancels the first-order terms and proves \eqref{masslogs}.
\end{proof}

\begin{corollary}\label{minorder}
The lower bound in \eqref{massbounds} is sharp in the limit $T\to\infty$. More precisely, with $v=\log(T/\bar m^2)$,
\[
 \frac{\rho_m(T)}{\rho_{m^0}(T)}
 =1+\frac{2(n-2)}{nv}\log\frac{\bar m^n}{\prod_i m_i}+O(v^{-2}).
\]
Every positive generalised Stieltjes representation of $H_m^{\rm sq}$ has order at least $\nu$. For $H_m$ the lower bound is $\nu+1$.
\end{corollary}
\begin{proof}
The ratio follows by division. For a positive probability measure on nonnegative rates, the average of $(1+rs)^{-\alpha}$ is bounded below by a positive constant times $s^{-\alpha}$ as $s\to\infty$, by restricting to a bounded interval of positive mass. By \eqref{masslogs} the two functions decay as positive constants times $t^{-\nu}(\log t)^{n-2}$ and $e^{-\nu-1}(\log e)^{n-2}$, respectively, where $e$ denotes excess energy. This gives the two obstructions.
\end{proof}

\begin{theorem}\label{response}
Let $f(T)$ be the $n$-particle density with unit masses, $n\ge3$. For $T>n^2$ and $\sum_i\delta_i=0$ one has
\[
     \rho_{\bb+\delta}(T)=f(T)+Q_n(T)\sum_i\delta_i^2+O(|\delta|^3),
\]
where
\begin{equation}\label{quadmass}
 Q_n=\frac{2T(n^2-T)f''+(2n^2+(n-7)T)f'+(n-3)f}{n(n-1)} .
\end{equation}
In particular
\[
       \frac{\binom n2}{T+n(n-2)}
             <\frac{Q_n(T)}{f(T)}<\frac14 .
\]
\end{theorem}
\begin{proof}
The integral over the gaps in \eqref{tree}, before grouping any factors, is jointly real analytic in the masses and excess energy near every positive mass vector and $e\ge0$ after removing $e^{\nu-1}$. This follows by uniform analyticity on the closed simplex. The change in \eqref{cutnorm} from $T$ to $e$ is analytic above threshold. At equal masses, permutation symmetry forces a common first derivative and a Hessian with constant diagonal $a$ and constant off-diagonal $b$. Thus $Q_n=(a-b)/2$.

For the differential identity use the massive Bessel representation
\[
 \int_{\R^d}\frac{dy}{R_m(y)-T}
  =2^{n-1}\int_0^\infty r I_0(\sqrt T r)\prod_i K_0(m_i r)\,dr ,
            \qquad |T|<M^2 .
\]
It follows by the two gamma integrations of Section~\ref{banana} with the individual masses inserted. The Bessel equations give, for either side $Z$,
\[
      (\partial_{m_i}^2+m_i^{-1}\partial_{m_i})Z
                    =4(T\partial_T^2+\partial_T)Z .
\]
Both operators insert $r^2$ under the integral and differentiation is dominated on compact subdiscs. This use of the position-space equations is related to \cite{MMS}. Continue the identity and take the jump to obtain it for $\rho_m$. To justify the mass derivatives locally on the cut, split the dispersion integral at two fixed energies enclosing the given $T$ strictly above threshold. On the middle interval the density is jointly analytic and the Cauchy integral continues on each bank by contour deformation. For the two outer intervals one can insert a smooth cutoff equal to one near $T$ and use the original rapidity integral for the complement. The integrand and its first two mass derivatives there are dominated at infinity by a constant times $R_m^{-1}$, uniformly near the given masses.

The scaling law $\rho_{s\bb}(T)=s^{-2} f(T/s^2)$ gives first mass derivative $-2(f+Tf')/n$ in each coordinate. Differentiating twice on the diagonal and using the differential identity gives
\[
   na+n(n-1)b=6f+14Tf'+4T^2 f'',\qquad
   a=4(Tf''+f')+2(f+Tf')/n .
\]
Elimination proves \eqref{quadmass}.

For the bounds perturb only the first two masses by $z,-z$. The kernel ratio of Theorem~\ref{splitineq} is $1+2z^2/S+O(z^4)$ uniformly for $S\ge4$. Thus $Q_n/f$ is the mean of $1/S$ in the normalised equal-mass phase space. Since $S=(p_1+p_2)^2$ is nonconstant with $S>4$ almost everywhere, the upper bound follows. Summing the pair invariants gives $\sum_{i<j}(p_i+p_j)^2=T+n(n-2)$. Symmetry and strict Jensen applied to $1/S$ give the lower bound.
\end{proof}

\begin{corollary}\label{nearmax}
For five masses in some neighbourhood of the unit vector the density has a unique maximum point, real analytic in the masses. At fixed sum five the maximum value is
\[
 \rho(T_*)+\frac{\rho(T_*)+T_*(25-T_*)\rho''(T_*)}{10}
             \sum_i\delta_i^2+O(|\delta|^3).
\]
The quadratic coefficient is strictly positive.
\end{corollary}
\begin{proof}
At large $T$ the radial argument of Theorem~\ref{peak} applies with weights $m_i m_j$ in Jensen's inequality. It gives strict decrease as soon as
\[
 T\ge\sum_i m_i^2+2\cosh(3)\sum_{i<j}m_i m_j .
\]
This bound is uniform in a compact neighbourhood of the unit vector. At zero excess energy the derivative in $e$ is positive by \eqref{cutnorm}. On the remaining compact interval the derivative stays away from zero outside a small neighbourhood of the original maximum. There the implicit function theorem and strict negative second derivative give a unique critical point. Symmetry makes its first variation vanish at fixed sum, so substituting its location into Theorem~\ref{response} changes no quadratic term.
\end{proof}

\subsection{Reconstruction for arbitrary positive masses}
Bönisch et al.\ \cite{BF} give the four-loop Picard--Fuchs system and numerical continuation for arbitrary masses. Here we construct a one-variable series from equal-mass data with a uniform error bound at fixed total mass. Scale the masses and energy so that $M=n$, using
$\rho_{s m}(T)=s^{-2}\rho_m(T/s^2)$. The excess energy remains fixed throughout the deformation below.

\begin{theorem}\label{reconstruct}
Fix $n\ge3$ and $T>n^2$. Put $f(T)=\rho_{\bb}(T)$. Every mass derivative
\[
      g_\alpha(T)=\left.\partial_m^\alpha\rho_m(T)\right|_{m=\bb}
\]
is a differential operator in $T$ with rational polynomial coefficients applied to $f$. For any positive vector $m$ of sum $n$ these derivatives yield a convergent series for $\rho_m(T)$ with the remainder bound \eqref{massTail} below. For $n=5$ the only required period data at $T$ are $f,f',f'',f'''$.
\end{theorem}
\begin{proof}
Let $e_i$ denote the $i$-th standard vector and set $D_T=T\partial_T$, $P_T=T\partial_T^2+\partial_T$. Multiplying the mass differential equation in Theorem~\ref{response} by $m_i$ and differentiating gives
\begin{equation}\label{massrec}
 g_{\beta+2e_i}
     =4P_T(g_\beta+\beta_i g_{\beta-e_i})-(\beta_i+1)g_{\beta+e_i},
\end{equation}
where terms with negative indices are zero. This computes every derivative of a given degree having some repeated index, from lower degrees. For a square-free index $\alpha=\beta+e_j$ of degree $k$, differentiate
$\sum_i m_i\partial_{m_i}\rho_m=-2(1+D_T)\rho_m$ by $\partial_m^\beta$. Permutation symmetry at unit masses gives
\begin{equation}\label{sfrec}
 (n-k+1)g_\alpha
      =-(k+1+2D_T)g_\beta-\sum_{i\in{\rm supp}(\beta)}g_{\beta+e_i}.
\end{equation}
The last sum uses repeated indices already computed. Starting with $g_0=f$ proves the differential assertion. For five masses $L_B f=0$ and $p(T)\ne0$, so all derivatives reduce to the four indicated data.

Write $m=\bb+\delta\ne\bb$ and $F_\delta(z)=\rho_{\bb+z\delta}(T)$. At zero the coefficient of $z^k$ is $\sum_{|\alpha|=k}g_\alpha\delta^\alpha/\alpha!$. Choose $a>0$, $b>1$ with
\[
  \epsilon=\min\{1-a\max_i\delta_i,\,1+b\min_i\delta_i\}>0.
\]
For $-a<\Re z<b$ all deformed masses have real part at least $\epsilon$. Use the gap integral leading to \eqref{tree} before dividing the linear factors by the group masses. The numerator factors are $M_v(z)+ex_v$. The denominator factors before square roots are $2M_I(z)+e u$ with $I$ a group, $M_I(z)=\sum_{i\in I}(1+z\delta_i)$ and $u\ge0$. The excess energy $e$ and simplex weight are unchanged. Each denominator has real part at least $\epsilon$ times its value at zero and each numerator has absolute value at most $1+|z|\|\delta\|_\infty$ times its value there. With principal roots this proves holomorphy throughout the strip and the bound
\[
   |F_\delta(z)|\le f(T)
    (1+|z|\|\delta\|_\infty)^{n-2}\epsilon^{-3(n-1)/2}.
\]

Map the strip to the unit disc by
\[
  \xi(z)=\exp\left(\frac{i\pi(z+a)}{a+b}\right),\qquad
  w(z)=\frac{\xi(z)-\xi(0)}{\xi(z)-\overline{\xi(0)}}.
\]
This sends zero to zero. Put $w_*=w(1)$ and expand $F_\delta(z(w))=\sum c_k w^k$ with the inverse branch through zero. Each $c_k$ uses only the first $k+1$ Taylor coefficients in $z$. On $|w|=r$ one has
\[
 |z(w)|\le L_r=\max(a,b)+\frac{a+b}{\pi}\log\frac{1+r}{1-r},
\]
by solving for $\xi=(\xi(0)-w\overline{\xi(0)})/(1-w)$. Cauchy's estimate for $|w_*|<r<1$ gives
\begin{equation}\label{massTail}
 \left|\rho_m(T)-\sum_{k=0}^N c_k w_*^k\right|
 \le
 f(T)\frac{(1+L_r\|\delta\|_\infty)^{n-2}}{\epsilon^{3(n-1)/2}}
 \frac{(|w_*|/r)^{N+1}}{1-|w_*|/r} .
\end{equation}
This completes the reconstruction.
\end{proof}

For a balanced splitting of a single pair the ordinary series is already sufficient. In the notation of Theorem~\ref{response},
\[
 \frac{\rho_{(1+z,1-z,1,\ldots,1)}(T)}{f(T)}
       =\sum_{k\ge0}\binom{2k}k \E(S^{-k}) z^{2k},
       \qquad |z|<1.
\]
Indeed expand the two-particle ratio in Theorem~\ref{splitineq}. Since $S\ge4$, the tail after $k=K$ is bounded by $|z|^{2K+2}/(1-|z|^2)$. For five particles, $T=36$, $z=1/8$, using $K=14$ and the derivatives from \eqref{massrec}--\eqref{sfrec} gives
\[
          \rho_{(9/8,7/8,1,1,1)}(36)
                  =6.187598491612788584350319\ \pm10^{-24}.
\]
Thus the four homogeneous data at the equal-mass point give a cut for other masses. The statement concerns continuation in mass space at a fixed energy above threshold. It does not identify the differential equations in energy for different mass vectors.

\begin{corollary}\label{offmass}
For $\sum m_i=n$ and $T\in\C\setminus[n^2,\infty)$ put
\[
        Z_m(T)=\int_{\R^{n-1}}\frac{dy}{R_m(y)-T}.
\]
The recursions \eqref{massrec}--\eqref{sfrec} with initial function $Z_{\bb}$ and the strip substitution of Theorem~\ref{reconstruct} recover $Z_m(T)$. In \eqref{massTail} replace $f(T)$ by $\int_{n^2}^\infty f(v)/|v-T|\,dv$, which equals $Z_{\bb}(T)$ for real $T<n^2$. For $n=5$ at an ordinary point the input consists of $\Ical(T)$, its first three derivatives and the source $-120$.
\end{corollary}
\begin{proof}
Insert the dispersion integral over $v$ in place of the cut. The bound for $F_\delta(z)$ in the proof of Theorem~\ref{reconstruct} is a multiple of $f(v)$ independent of $v$. After division by $|v-T|$ it is integrable by the growth estimate for $R_m$. Thus holomorphy in the strip and the stated remainder follow by integration. The mass equations and scaling law used for the recursions hold for the integral itself by the Bessel calculation of Theorem~\ref{response}. In the five-particle case use \eqref{LB} with its source to reduce higher derivatives.
\end{proof}

For $T=-12$ and the same split pair, integrate the positive series above against $(v+12)^{-1}dv$ with the factor $f(v)$. Its relative tail bound is unchanged when measured against the equal-mass integral. The resulting four-loop value is
\[
         Z_{(9/8,7/8,1,1,1)}(-12)
                 =37.089606597877699667280782\ \pm10^{-24}.
\]

\subsection{The real part on the cut}
The same mass expansion controls the amplitude on both physical banks. The Cauchy kernel there first requires a local subtraction.

\begin{corollary}\label{banks}
Keep the notation of Theorem~\ref{reconstruct} and let $Z_m^\pm(T)=Z_m(T\pm i0)$ at $T>n^2$. Choose $0<h<T-n^2$, set $e_\pm=\sqrt{T\pm h}-n$ and put
\[
 D_h=\frac{\nu-1+n-2+3(n-1)/2}{2\sqrt{T-h}\,e_-},\qquad
 F_h=C_{\bb}e_+^{\nu-1}(1+e_+)^{n-2}.
\]
The recursions with initial function $Z_{\bb}^\pm$ recover $Z_m^\pm$. In the right side of \eqref{massTail} replace $f(T)$ by
\[
 (1+T/h) Z_{\bb}(0)+2h D_h F_h+\pi f(T).
\]
For the principal value alone omit the last term and start with $\Re Z_{\bb}^+$.
\end{corollary}
\begin{proof}
Write $F(z,v)=\rho_{\bb+z\delta}(v)$ and denote the prefactor of the geometric tail in \eqref{massTail}, divided by $f(T)$, by $A_r$. For $|w|\le r$ the proof there gives $|F(z(w),v)|\le A_r f(v)$. Outside $[T-h,T+h]$ we have $1/|v-T|\le (1+T/h)/v$. Inside that interval subtract $F(z,T)$ in the numerator. This leaves the principal value unchanged.

For $v$ in this interval, $f(v)\le F_h$ by \eqref{tree}. The logarithmic derivative in excess energy of a factor $a+be$ with $\Re a>0$ and $b\ge0$ has modulus at most $1/e$. Apply this inside the unnormalised gap integral, counting the threshold power, $n-2$ numerators and $3(n-1)$ inverse square roots. The same absolute majorant as for $F$ gives $|\partial_v F|\le A_r D_h F_h$. The subtracted quotient therefore has this bound throughout the interval. The inner and outer integrals and the term $\pm i\pi F(z,T)$ are holomorphic in the strip by local domination. Cauchy's estimate proves the assertion. Analytic continuation on each bank preserves the differential and scaling identities by the argument in Theorem~\ref{response}. Averaging the two banks gives the principal value.
\end{proof}

\section{Disjoint invariant masses from a single period}\label{pairs}
Normalise the measure in \eqref{phasenorm} by its total mass. At unit masses and $T>n^2$ consider $k\le\lfloor n/2\rfloor$ disjoint pairs and define
\[
 S_i=(p_{2i-1}+p_{2i})^2,\qquad X_i=4/S_i,\qquad
 d_j=4^{-j}\binom{2j}{j}.
\]
For a constant matrix element the joint law is the normalised distribution of the corresponding invariants in a decay. More generally its integrals against a nonnegative squared matrix element depending only on these invariants give the phase-space factor weighted by that element. Flux, coupling and identical-particle factors must be supplied for a particular process.

\begin{theorem}\label{joint}
Assume $n\ge3$. Set $m_{2i-1}=1+z_i$, $m_{2i}=1-z_i$ and leave the other masses equal to one. For $|z_i|<1$,
\begin{equation}\label{splitjoint}
 \frac{\rho_m(T)}{f(T)}=\E\prod_{i=1}^k(1-z_i^2X_i)^{-1/2},
 \qquad
 \E\prod_{i=1}^k X_i^{r_i}=
 \frac{[z_1^{2r_1}\cdots z_k^{2r_k}]\rho_m(T)}
      {f(T)\prod_{i=1}^k d_{r_i}} .
\end{equation}
Thus for $n=5$ the four values $f,f',f'',f'''$ at a single $T$ determine the joint law. For a function of $X$ with Euclidean Lipschitz constant $L$ on the unit cube, moments with each $r_i\le N$ give an approximation to its mean with error at most $L\sqrt{k/(4N)}$.
\end{theorem}
\begin{proof}
Use a tree joining each selected pair before all subsequent joins. The invariant domains and all upper kernels are unchanged. The ratio for each lower join in Theorem~\ref{splitineq} gives one factor in \eqref{splitjoint}. This argument first applies to real parameters. Absolute convergence since $0<X_i\le1$ gives the holomorphic identity and coefficient extraction. Apply Theorem~\ref{reconstruct} and polynomial density on the cube. For the quantitative assertion conditionally sample independent $B_i$ of laws $\operatorname{Binomial}(N,X_i)$. The conditional mean of the function at $B/N$ is a polynomial of degree at most $N$ in each coordinate. Cauchy--Schwarz bounds the error by $L$ times the square root of the sum of the conditional variances of $B_i/N$.
\end{proof}

For five particles let $X=X_1$ and $Y=X_2$. At $T=36$ we obtain, with each absolute error below $10^{-24}$,
\begin{align*}
 \E X&=0.819932594276743353361312,\\
 \operatorname{Var}(X)&=0.024782566347242593569685,\\
 \E(XY)&=0.664646346176001065208142,\\
 \operatorname{Cov}(X,Y)&=-0.007643112981389562056042 .
\end{align*}
In particular the two pairs are negatively correlated in these variables at this energy. The two ends of the range admit different analytic laws.

\begin{theorem}\label{pairlimits}
As $T\downarrow25$ the vector $10(1-X,1-Y)/(T-25)$ converges in moments and law to the first two coordinates of a $\operatorname{Dirichlet}(1/2,1/2,1)$ variable. As $T\to\infty$, under the probability measure reweighted by $XY/\E(XY)$, the variables $X,Y$ converge jointly to two independent $\operatorname{Beta}(1,1/2)$ variables. For the original measure,
\[
 \operatorname{Cov}(X,Y)\sim-\frac{(T-25)^2}{4800}\quad(T\downarrow25),
 \qquad
 \operatorname{Cov}(X,Y)\sim-\frac{24}{25(\log T)^2}\quad(T\to\infty).
\]
\end{theorem}
\begin{proof}
Take the two pairs as bottom joins in \eqref{tree}. The factor in that equation tends to one uniformly on the simplex. For the first join with gap $d$ one has $X=4/(2+ed)^2$, so $1-X=ed+O(e^2)$ uniformly. The second join has the same formula with a different gap. Since $T-25=e(10+e)$, the limit follows by aggregating the remaining two gaps. The covariance of the first two gaps is $-1/48$.

For high energy write $u=\log T$. The expansion at infinity proved in Theorem~\ref{Mahler} below gives
\[
 f(T)=T^{-1}A(u)+O(T^{-2}(1+u)^4),\qquad A(u)=20u^3+O(u)
\]
with $A$ polynomial. Indeed the leading term of $T\Ical$ is $-5\log^4(-T)$ and the other terms at this order have degree at most two. Evaluate the two banks at $u\mp i\pi$ and divide the difference by $2\pi i$. The convergent Frobenius series permits any fixed number of Euler derivatives of the remainder with the same estimate.

Write $\equiv$ for equality modulo this remainder and $(a)_{\underline j}=a(a-1)\cdots(a-j+1)$. Since $P_T=T^{-1}D_T^2$, \eqref{massrec} gives
$g_{\beta+2e_i}\equiv-(\beta_i+1)g_{\beta+e_i}$. For a square-free index of degree $j$, \eqref{sfrec} now reduces to
\[
 g_\alpha\equiv\frac{(-2)^j}{(5)_{\underline j}}\,T^{-1}A^{(j)}(u).
\]
In fact each repeated term in that equation contributes $-g_\beta$ before the minus sign, and $(1+D_T)(T^{-1}A)=T^{-1}A'$. These reductions follow inductively in total degree, using only finitely many Euler derivatives at each step.

For each nonzero index $\alpha_i=r$ the factor relative to the square-free expression is $(-1)^{r-1}(r-1)!$. Thus in the Taylor series the sum for each occupied coordinate is $\log(1+\delta_i)$, coefficientwise at the indicated precision. To obtain positive powers of $j$ specified pair variables one must occupy at least $j$ coordinates. Since each additional coordinate differentiates the cubic $A$ once more, the leading power of $u$ comes from exactly one coordinate per pair. Summing the two choices for that coordinate replaces the logarithm by $\log(1-z_i^2)$. For $j=1,2$ and fixed positive $r_i$ we therefore obtain from \eqref{splitjoint}
\[
 \E\prod_{i=1}^j X_i^{r_i}\sim
 \frac{2^j(3)_{\underline j}}{(5)_{\underline j}\,u^j}
 \prod_{i=1}^j \frac{1}{r_i d_{r_i}} .
\]
In particular $\E X\sim12/(5u)$ and $\E(XY)\sim24/(5u^2)$, giving the covariance. Under the reweighted law the limiting moment of orders $a,b$ is the product of the factors $d_1/((r+1)d_{r+1})$ for $r=a,b$. Each equals $r!/(3/2)_r$, the beta moment. Compactness and polynomial approximation complete the proof.
\end{proof}

The reweighting favours configurations with small pair masses. Under the original law both $X$ and $Y$ tend to zero in probability. 
\section{Negative covariance at all energies}\label{negative}
The two asymptotic regimes of Theorem~\ref{pairlimits} suggest a sign question for the full distribution. We prove the sign for a specified pair of functions of the invariants. A claim of negative association for arbitrary increasing test functions would be stronger.

\begin{theorem}\label{covariance}
On five-body phase space in $1+1$ dimensions with unit masses and for all $T>25$,
\[
  \operatorname{Cov}\left(\frac4{(p_1+p_2)^2},\frac4{(p_3+p_4)^2}\right)<0.
\]
\end{theorem}
Put $f_0=f$, $f_1=f\,\E X$ and $f_2=f\,\E(XY)$ in the notation of Section~\ref{pairs}. The target is strict positivity of $f_1^2-f_0 f_2$. Our proof uses two finite certificates with an overlap. One is a sign test in the threshold variable $w$. The other bounds a logarithmic expansion of the three weighted spectral densities. We give the analytic bounds and the precise finite inequalities in the two parts of the proof.

\subsection{From threshold through $T=169$}
Write $F_j=f_j/(20c(1-w)^3)$ and $F=F_0=wA^*(w)$. We give details of the first certificate to specify a short recurrence over the rationals. Conjugating $D_T$ by $(1-w)^3$ gives the operator
\[
         D=\frac{5-3w}4\big((1-w)\partial_w-3\big).
\]
The corresponding operator for $P_T$ is $P=(1-w)^2(5-3w)^{-2}D^2$. Use \eqref{massrec} and \eqref{sfrec} with these operators and initial value $F$. Denote their outputs by $g_{a_1\ldots a_l}$, listing the positive entries of a mass multi-index. In just this computation the common prefactor has been removed. Equation \eqref{splitjoint} gives
\begin{equation}\label{signweights}
 F_1=2(g_2-g_{11}),\qquad
 F_2=4(g_{22}-2g_{211}+g_{1111}).
\end{equation}
Let $b_k=[w^k](F_1^2-FF_2)$. The exact checks in \texttt{low\_covariance} are
\begin{equation}\label{lowchecks}
  b_0=\cdots=b_3=0,\qquad b_4=1/12,\qquad
                  b_k>0\quad (5\le k\le560).
\end{equation}
For reproduction one can use \eqref{accel}. A faster recurrence used in the code is obtained from \eqref{LB} or \eqref{rec} by putting $r=(1-w)^2/(5-3w)^2$ and applying
\[
 (D+1)^4-r A_D+r^2 D^2(259D^2+26)-225r^3 D^2(D-1)^2
\]
to $F$, where $A_D=35D^4+70D^3+63D^2+28D+5$. Multiply on the left by $4^4(5-3w)^6$ and set the result to zero. Start with $F=w+16w^2/5+O(w^3)$. For $k=3,\ldots,564$ solve at degree $k-3$ for $[w^k]F$. The coefficient is nonzero by \eqref{cutrec} and the invertible local change of coordinate. The coefficient at offset $j$ in the image of $w^k$ is polynomial of degree at most four in $k$ for $-4\le j\le10$ and zero at other offsets. This follows by iterating the displayed formula for $D$. The code obtains each polynomial by interpolation at $0,\ldots,4$ with negative output degrees set to zero. Apply \eqref{signweights} and convolve the coefficients to obtain \eqref{lowchecks}.

For the tail take concentric discs with radii $r_k=0.996-0.004k$ for $0\le k\le4$. The initial norm is at most $(1-r_0)^{-4}<4\cdot10^9$ by \eqref{accel}. From disc $k-1$ to disc $k$ the operator $D$ has norm below $1100$ by Cauchy's estimate. Also $|(1-w)/(5-3w)|\le1$. It follows by the two mass recursions that at order $k\le4$ the norm on disc $k$ is at most $4\cdot10^9(10^4)^k$. Indeed the repeated-index step at that order uses at most three applications of $4P$ counted with multiplicity and three terms of the preceding order. In the square-free step first use the repeated-index bound
\[
  \frac{12\cdot1100^2}{10^8}+\frac3{10^4}<0.146
\]
relative to the proposed bound, then use $(5+2\cdot1100)/10^4+3\cdot0.146<1$ for the remaining step. Thus $|F_1^2-FF_2|<10^{40}$ on the final disc, of radius $49/50$. For $0<w\le4/5$ the absolute tail after degree $560$, divided by $w^4$, is bounded by
\[
    10^{40}(5/4)^4(40/49)^{561}/(1-40/49)<1/12 .
\]
This proves the sign through $T=169$.

\subsection{A Mellin expansion for the weighted cuts}
The squared multinomial factors in the compact period are classical for the banana graph \cite[Eq.~(2.12)]{BF}. For the physical cut the logarithmic coefficients can be obtained from the Bessel representation. We need them simultaneously for the three weights in \eqref{signweights}. Denote harmonic sums by $H_n^{(d)}=\sum_{l=1}^n l^{-d}$ and put $H_n=H_n^{(1)}$. Let $L$ be a formal variable and set
\[
 A_k=L+H_k,\quad B_k=2k A_k-1,\quad
 C_k=k(2k-1)A_k-2k+\tfrac12 .
\]
Here these letters denote sequences of polynomials, independently of \eqref{rec}. Define the associative product of sequences by
\[
      (U\star V)_n=\sum_{k=0}^n\binom nk^2 U_k V_{n-k}.
\]
It is ordinary multiplication of series with coefficients divided by $(n!)^2$. With $G=4A\star C-2B\star B$, set
\[
 Q_{j,n}(L)=(A^{\star(5-2j)}\star G^{\star j})_n
           =\sum_{m=0}^5 q_{j,n,m}L^m,\qquad j=0,1,2.
\]

\begin{lemma}\label{logseries}
For $u=\log T$ and $T>25$ there are convergent expansions
\begin{equation}\label{expph}
 T f_j(T)=\sum_{n\ge0} T^{-n} P_{j,n}(u),\qquad
 P_{j,n}(u)=\sum_{m=2}^5 2^{5-m}m!\,q_{j,n,m}\,[h^{m-2}] E_n(h,u),
\end{equation}
where the exponential needed through degree three is
\[
 E_n(h,u)=\exp\left((u-2H_n)h-(\zeta(2)+H_n^{(2)})h^2
              +\tfrac23(\zeta(3)-H_n^{(3)})h^3\right).
\]
\end{lemma}
\begin{proof}
An expansion of the indicated shape exists by the regular singular equation for $Tf_0$ at $T=\infty$. Its indicial polynomial is the fourth power, as seen from the operator just used before conjugation. Frobenius series converge for $|1/T|<1/25$ with a fixed logarithm, since the nearest further singularity is at $1/25$. Equations \eqref{massrec}, \eqref{sfrec} and \eqref{splitjoint} preserve the shape and the upper degree three, since $P_T=T^{-1}D_T^2$.

We determine the polynomials from the poles of a Mellin integral. For $\Re s>0$ the two gamma integrations of Section~\ref{banana} give
\[
 \int_{25}^\infty T^{-s}\rho_m(T)\,dT
      =\frac{64}{\Gamma(s)^2}
          \int_0^\infty y^{2s-1}\prod_{i=1}^5 K_0(2m_i y)\,dy
\]
along the paired mass variation. For $f_j$ take the coefficient of $z_1^2\cdots z_j^2$ and multiply by $2^j$. Interchange follows from \eqref{splitjoint} on the left and local uniform bounds for $K_0$ on the right. At infinity its mass derivatives decay exponentially and at zero the logarithmic expansion is
\[
 K_0(2my)=\sum_{k\ge0}\frac{y^{2k}}{(k!)^2}
           m^{2k}(L+H_k-\log m),\qquad L=-\log y-\gamma_{\rm E},
\]
where $\gamma_{\rm E}$ is Euler's constant. The first three coefficients in $m-1$ inside this series are $A_k,B_k,C_k$. Hence the paired extraction on the product yields $Q_{j,n}(L)/(n!)^2$ at $y^{2n}$.

At $s=-n+h$ only that coefficient contributes to the principal part, by integrating the expansion on $(0,1)$ with a finite remainder. The integral of $y^{2h-1}L^m$ has principal part that of $m!e^{-2\gamma_{\rm E} h}/(2h)^{m+1}$, by the binomial theorem. Multiply by
\[
 \frac{64}{(n!)^2\Gamma(-n+h)^2}
     =\frac{64h^2}{\Gamma(1+h)^2}
            \prod_{l=1}^n(1-h/l)^2.
\]
The log gamma expansion cancels Euler's constant. The coefficient of $h^{-1}$ after multiplication by $e^{uh}$ gives exactly the polynomial in \eqref{expph}. Indeed on the left the Mellin integral of $T^{-s-n-1}\log^k T$ from any positive lower bound to infinity has principal part $k!h^{-k-1}$. This uses the existing convergent expansion, so no contour estimate for inverse Mellin integration is needed.
\end{proof}

\subsection{The remaining interval}
We complete the proof of Theorem~\ref{covariance}. Set $v=u-5\ge0$. Define $c_{n,k}$ by
\[
 T^2(f_1^2-f_0 f_2)
    =\sum_{n\ge0}e^{-n(5+v)}\sum_{k=0}^6 c_{n,k}v^k .
\]
At index zero the polynomials in \eqref{expph} for $j=0,1,2$ are respectively
\[
 20u^3-120\zeta(2)u+80\zeta(3),\qquad
 48u^2-48u-96\zeta(2),\qquad 96u-128 .
\]
The finite comparisons in \texttt{high\_covariance} give, componentwise,
\begin{align*}
 (c_{0,k})_{k=0}^6 &\ge (76668,79895,32962,5632,384,0,0),\\
 \left(\sum_{n=1}^{90}\frac{|c_{n,k}|}{148^n}\right)_{k=0}^6
     &< (25987,26233,10745,2304,296,25,2).
\end{align*}
Use $148<e^5<169$. Since $e^{-nv}v^j\le1$ for $n\ge1$ and $j=1,2$, the last two errors can both be charged to degree four. Thus the part through index $90$ exceeds $10(1+v^4)$.

For clarity, to reproduce the comparisons use $1.644<\zeta(2)<1.645$ and $1.202<\zeta(3)<1.203$, obtained by $300$ terms and integral bounds. Each coefficient of $P_{j,n}(5+v)$ depends affinely on the two zeta values. Evaluate at the four corners and round out to multiples of $10^{-6}$. Multiply the resulting coefficient intervals by ordinary convolution in $v$ and in the index $n$ to bound the $c_{n,k}$. The code performs this step with integers.

To control the tail use the sum of absolute coefficients as polynomial norm. For $k\le n$ the norms of $A_k,B_k,C_k$ are bounded by $n+2$, $3(n+2)^2$, $5(n+2)^3$ respectively. Hence
\[
      \|Q_{j,n}\|\le38^2(n+2)^9\,25^n.
\]
Indeed the sum of squared multinomial coefficients is at most the square of their sum. Each of the four needed coefficients of $E_n(h,5+v)$ has norm in $v$ at most $100(n+2)^3$, by expanding the cubic exponential through degree three and using $H_n\le n$, $\zeta(2),\zeta(3)<2$. Thus
\[
 \|P_{j,n}(5+v)\|\le10^8(n+2)^{12}25^n,\qquad
 \sum_k |c_{n,k}|\le2\cdot10^{16}(n+2)^{25}25^n.
\]
For $n\ge91$ one has $e^{-nv}v^k\le1+v^4$ for $0\le k\le6$. The ratio of successive majorants is below $1/2$. The tail divided by $1+v^4$ is at most $4\cdot10^{16}\cdot93^{25}(25/148)^{91}<1$. This proves positivity on the second interval and hence on all $T>25$.

\section{A Mahler measure from two solutions}\label{mahler}
For $T<0$ put $m(T)=\E_\theta\log(R(e^{i\theta})-T)$, the logarithmic Mahler measure of $R-T$. Define the bilinear expression
\[
 \B_B(f,g)=f(pg'')'-f'pg''+pf''g'-(pf'')'g+q(fg'-f'g).
\]
\begin{theorem}\label{Mahler}
For every $T<0$,
\[
                       \B_B(P,\Ical)(T)=120\,m(T).
\]
\end{theorem}
\begin{proof}
Differentiation gives $P L_B\Ical-\Ical L_B P=-120P=120m'$. To determine the constant write $T=-s$, $u=\log s$. We need the absence of the cubic term in the large-momentum expansion. We prove directly that
\begin{equation}\label{energy}
                       s\Ical(-s)=5u^4+O(u^2).
\end{equation}
Write $w=\max y_j-\min y_j$ and $H=\log R(e^y)$. Then $H=w+\delta$, $0\le\delta\le\log25$. In each of the $5!$ orderings of the five coordinates, including $y_0=0$, the four successive differences $d_j$ are positive, sum to $w$ and have absolute Jacobian one. Factoring out the leading term in each sum in $R$ gives $\delta\le4(e^{-d_1}+e^{-d_4})$.

Replacing $H$ by $w$ in the integral of $(1+e^{H-u})^{-1}$ costs $O(u^2)$. Indeed the absolute derivative of $h\mapsto(1+e^{h-u})^{-1}$ between $w$ and $H$ is at most $25 e^{-|w-u|}$. On a simplex at fixed $w$ the integral of $e^{-d_1}$ in the three free coordinates is $\int_0^w e^{-t}(w-t)^2dt/2\le w^2/2$, and the same holds for $d_4$. What remains is $20\int_0^\infty w^3/(1+e^{w-u})\,dw$. Subtracting the step $\bb_{w<u}$ leaves an odd kernel in $w-u$ with exponential decay. Extending the difference integral to the full line costs an exponentially small error. The cubic coefficient cancels, proving \eqref{energy}.

At infinity write $Y=T\Ical(T)$, $D_T=T\,d/dT$. Equation \eqref{LB} takes the form
\[
          D_T^4Y+\sum_{j=1}^3 T^{-j}Q_j^*(D_T)Y=-120
\]
with polynomials of degree at most four. Applying $D_T$ gives a regular singular homogeneous equation at $1/T=0$ with exponent zero of multiplicity five. The Frobenius expansion has an initial polynomial in $u$ of degree at most four and a remainder $O(s^{-1}(1+u)^4)$, also after three Euler derivatives. By \eqref{energy} that polynomial is $-5u^4+O(u^2)$.

Substitute $P=-1/T+O(T^{-2})$, $p=T^5+O(T^4)$ and $q=5T^3+O(T^2)$ into $\B_B$. At the leading order $\B_B(-1/T,Y/T)$ with coefficients $T^5,5T^3$ is exactly $-D_T^3Y$. We obtain $\B_B(P,\Ical)=120u+o(1)$, while $m(T)=u+O(s^{-1})$. The constant is zero.
\end{proof}

For $T<-25$ one has $m(T)=\log(-T)-\sum_{n\ge1} D_n/(nT^n)$. This logarithmic series is of the form occurring in toric regulators \cite{DK,GK}. We next establish a necessary residue property of the natural symbol, keeping separate the construction of a global higher Chow class.

\subsection{Two boundary identities}
The same bilinear expression also gives the accumulated spectral measure. Write $K(T)=\Pr(R(e^{i\theta})\le T)$ for all real $T$, and $V(T)=\int_{25}^T\rho(v)\,dv$ for $T>25$. Boundary values are denoted by subscripts $+$ and $-$.

\begin{corollary}\label{boundary}
For $T>25$ one has
\[
    \B_B(P,\rho)(T)=-120,\qquad
    \B_B(\rho,\Ical_\pm)(T)=120\big((2\pi)^4-V(T)\big).
\]
For $0<T<25$ away from $1,9$ one has $\B_B(k,\Ical)(T)=-120K(T)$.
\end{corollary}
\begin{proof}
Continue Theorem~\ref{Mahler} from negative $T$ to the slit plane $\C\setminus[0,\infty)$ using the principal logarithm. The jump of $m$ equals $-K(T)$ since the argument of $R-T$ on the upper bank is $-\pi$ when $R<T$. On $T>25$ only $\Ical$ jumps in the bilinear expression, while on the compact cut only $P$ jumps and $\mathcal J P=k$. This proves the first and third identities.

For $9<T<25$, Lemma~\ref{wick} gives the continuation $\rho=-(2\pi)^4k$ through $25$ because $\nu-1=1$. Thus $\B_B(\rho,\Ical)\to120(2\pi)^4$ from below. Its derivative is $-120\rho$, holomorphic across the threshold. It therefore has the same continued value from both sides and integrating gives the second identity.
\end{proof}

In particular $((2\pi)^4-\B_B(\rho,\Ical_\pm)(25+t)/120)/t^2$ is completely monotone on $t>0$ by Proposition~\ref{alln}. The boundary identities concern the physical density and its cumulative integral. No choice of a basis of logarithmic solutions at $T=25$ enters them.

\section{The coordinate symbol and the reconstruction of a section}
We work with rational coefficients in Milnor $K$-theory. The elementary residue argument applies without a bound on the number of variables.
\begin{proposition}\label{tame}
Let $k$ have characteristic zero and $T\in k^\times$. In the function field of a component of $R=T$ inside the torus, the symbol $\{t_1,t_2,t_3,t_4\}$ has zero residue at every discrete valuation trivial on $k$. The assertion holds with any number of variables for the same product of sums with all coefficients one.
\end{proposition}
\begin{proof}
Write $v_j=v(t_j)$ and $v_0=0$. If all valuations vanish there is nothing to prove. Otherwise $\min v_j+\min(-v_j)<0$. Since $v(T)=0$, the leading parts cancel in at least one of the sums $\sum t_j^{\pm1}$. Fix one of its minimal indices $j_0$. The units $u_j=(t_j/t_{j_0})^{\pm1}$ for the other minimal indices satisfy $1+\sum\bar u_j=0$ in the residue field.

Their exponents are linearly independent in the rational kernel of the valuation on the character lattice. Complete them to a basis of this kernel and add one character of nonzero valuation, clearing denominators. By multilinearity and rational alternation the new symbol is a nonzero integer multiple of the original one. Its residue is a multiple of a symbol containing all the $\bar u_j$.

If nonzero elements $a_1,\ldots,a_r$ sum to one, then $\{a_1,\ldots,a_r\}=0$. Indeed when $a_r\ne1$, divide the first $r-1$ elements by $1-a_r$ and use induction on the normalised term. All other terms vanish by the Steinberg relation. The case $a_r=1$ is immediate. Apply this with $a_j=-\bar u_j$, since signs are torsion.
\end{proof}

This proves unramifiedness in the function field. Lifting the class globally in higher Chow theory and comparing the lift with the physical amplitude are additional problems. The three-loop construction of \cite{BKV} includes both steps. The next assertion specifies a local analytic test for such a comparison at four loops.

\begin{proposition}\label{section}
Work on a simply connected domain of ordinary points, with derivation $\partial$. Let $\mathcal L=\partial^2 p\,\partial^2+\partial q\,\partial+r$ in composition notation. In a rank-four flat bundle with nondegenerate horizontal alternating form $\langle\, ,\,\rangle$, let $\omega$ solve $\mathcal L\omega=0$. Primes denote covariant derivatives. Suppose $\omega,\omega',\omega'',\omega'''$ form a basis and $\langle\omega,\omega'\rangle=0$. Then $c=p\langle\omega,\omega'''\rangle$ is a nonzero constant. The assignment
\[
       \nu\longmapsto y=\langle\nu,\omega\rangle
\]
is a bijection from sections with $\nu'=(s/c)\omega$ to solutions of $\mathcal Ly=s$. Changing by a homogeneous solution corresponds to adding a flat section.
\end{proposition}
\begin{proof}
Differentiation gives $\langle\omega,\omega''\rangle=0$ and $h=\langle\omega,\omega'''\rangle=-\langle\omega',\omega''\rangle$. Nondegeneracy makes $h$ nowhere zero. Also $\langle\omega',\omega'''\rangle=-h'$, so $2h'=\langle\omega,\omega''''\rangle=-2(p'/p)h$.

Given $y$, define $\nu$ by the four equations $\langle\nu,\omega^{(j)}\rangle=y^{(j)}$ for $0\le j\le3$. Differentiating the first three shows that $\nu'$ is orthogonal to $\omega,\omega',\omega''$, hence belongs to the line of $\omega$. The last equation and $\mathcal L\omega=0$ give $p\langle\nu',\omega'''\rangle=\mathcal Ly=s$. This fixes the factor $s/c$. Conversely the four identities follow by differentiation when $\nu'=(s/c)\omega$, and one more derivative gives the scalar equation.
\end{proof}

For \eqref{LB} take $\partial=d/dT$ and the displayed coefficients there. In a weight-three polarised variation of Calabi--Yau type the orthogonality is supplied by Griffiths transversality. The proposition reconstructs an analytic section once the bundle, the pairing and the cyclic vector have been specified. In particular a proposed banana regulator satisfying the indicated derivative with $s=-120$ and regular pairing at $0,1,9$ would give $\Ical$ by Theorem~\ref{unique}. The existence of such a motivic lift remains open in this argument.

\section{Code and reproducibility}\label{code}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935174}{10.5281/zenodo.25935174}. The archive README lists the scripts and gives the commands for reproducing the checks.

The companion file \texttt{verify.py} runs with Python 3.10 or later and uses only the standard library. Execute \texttt{python -B verify.py} with assertions enabled. The expected output is in \texttt{results.txt}. All bounds use rational centres and rational radii.

The program checks the four Bessel polynomials and the degree-six identity used in Theorem~\ref{unique} by evaluation at seven points. The backward recurrence and \eqref{bound} give Table~\ref{table}.

For an independent check of Theorem~\ref{Mahler} at $T=-12$, let $M_n^*=\CT((25-R)^n)$, so that $0\le M_n^*\le25^n$. We use
\begin{align*}
 m(-12)&=\log37-\sum_{n\ge1}\frac{M_n^*}{n\,37^n},\\
 P^{(j)}(-12)&=j!\sum_{n\ge0}
      \binom{n+j}{j}\frac{M_n^*}{37^{n+j+1}}.
\end{align*}
Compute $M_n^*$ by the binomial transform of the compact multinomial moments. For $j\le3$ and cutoff $K=240$ the majorant for the tail of the second sum has ratio at most $(25/37)(K+j+2)/(K+2)$. For the first sum $25/37$ suffices. Use $\log37=5\log2+\log(37/32)$ and the series of $2\operatorname{arctanh}((v-1)/(v+1))$ for $\log v$. This gives
\[
            m(-12)=2.803097055553496807554566\ \pm10^{-24}.
\]
The interval for $\B_B(P,\Ical)-120m$ contains zero and lies in $(-10^{-24},10^{-24})$.

For the physical cut, \texttt{cut\_coefficients} implements \eqref{cutrec}. The successive differences of $m_j$ check positivity of all mixed moments $\E(2r)^j(1-2r)^k$ for $j+k\le280$. The function \texttt{peak} checks \eqref{signs}, the tail of the scaled derivative, the two signs bracketing the zero, and both intervals in Theorem~\ref{peak}. The physical values in Table~\ref{physical} use \eqref{accel} and \eqref{tail}. At $e=1$ the program also checks agreement with the untransformed series. The script also checks the plotted ordinate at every sample in Figure~\ref{densityplot} with error below $10^{-5}$. The enclosures for $\pi$ use the alternating arctangent series in Machin's identity, and those for $\sqrt5$ use integer square roots.

For the unequal pair the function \texttt{split\_pair} encloses the first four Taylor coefficients of $f$ at $T=36$. It first expands $eH(e)$ about $e=1$. For coefficient $j\le3$ the summand at $k$ is bounded by $\binom{k+1}j\binom{k+3}3 2^{-k}$. Starting at $k=281$ the ratio decreases and is below one. Substitute $e=\sqrt{36+(T-36)}-5$, multiply by $10c$ and use \eqref{LB} to extend the series. The mass recurrences act on these Taylor coefficients through total order $28$, retaining rational error bounds. For a single split only derivatives in the two selected masses are needed. For the off-cut calculation at $T=-12$ the program starts from Corollary~\ref{bounds}, keeps the source $-120$ in the Taylor recurrence and then applies the same mass operations.

For two disjoint pairs a separate implementation on sorted multi-indices applies \eqref{massrec} and \eqref{sfrec} and extracts the coefficients of \eqref{splitjoint}. It checks the equality of the two first moments within the enclosures and the signs of the variance and covariance at $T=36$. The script reads the plotted coordinates from \texttt{main.tex} in the same directory.

The functions \texttt{low\_covariance} and \texttt{high\_covariance} implement the complementary certificates of Section~\ref{negative}. The first uses interpolation of the differential operator and exact rational comparisons of the convolution coefficients. The second uses the Mellin polynomials, including all rounding and tail bounds.

\section{Open questions}
The equal-mass maximum in Theorem~\ref{peak} persists locally by Corollary~\ref{nearmax}. A global question is whether every positive five-mass vector has a single maximum. The comparison in Theorem~\ref{splitineq} orders values at fixed energy. It gives no direct order on the derivatives. The mass recurrences permit separate tests of the stationary equation on compact subsets of the mass simplex. Uniform estimates as one mass tends to zero would be needed to treat its boundary by this approach.

Theorem~\ref{stieltjes} uses a binary tree in which every nonroot join of more than two leaves is a direct child of the root. For nine particles this is impossible. The same factors now enter more than one proposed cancellation. It would be useful to determine whether the normalised density is completely monotone in excess energy at every particle count, and whether order four can be lowered for five equal masses. The integrated result of Proposition~\ref{alln} remains valid independently of these questions.

Theorem~\ref{balanced} applies to all positive masses in squared energy. Corollary~\ref{minorder} gives the sharp lower bound for $n=2$ and leaves a gap for larger $n$. For five equal masses the order in excess energy lies between three and four. Can the lower endpoint be attained in either variable for $n\ge3$? Corollary~\ref{radii} fixes the support endpoint. Determining the local singular exponent there could improve the bounds on the order and on the Taylor coefficients.

Theorem~\ref{covariance} controls a single mixed moment. Does the covariance stay nonpositive for every pair $X^a,Y^b$ with positive integer exponents? The Mellin method gives polynomial expansions for any fixed exponents, but a uniform answer would require bounds in both exponents. A related question is whether decreasing cuts on the two disjoint pair masses are negatively correlated.

\end{document}